\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\Cp}{\mathbb C_p}
\title{A mixed-refinement cyclotomic Artin formula}
\author{}\date{}
\begin{document}\maketitle
\begin{abstract}
For a nonordinary newform of weight at least two and an imaginary
quadratic field in which an odd prime splits, we give a cyclotomic Artin
formula for each of the two mixed refinements of the base change.
The two restrictions are equal and are given by half of the sum of the
cross products of the two classical refinements and their quadratic twists.
We prove the formula by exploiting separate small slope bounds before
cyclotomic restriction, and double zeros after restriction.
\end{abstract}

\section{Statement and normalization}
Let $p$ be odd and split as $\mathfrak p\bar{\mathfrak p}$ in an imaginary
quadratic field $K$. Let $f$ be a normalized cuspidal newform of weight
$k+2$ with $k\geq0$, and level prime to $p$, without CM by $K$.
The roots $\alpha,\beta$ of its Hecke polynomial at $p$ are distinct.
Write $d=k+1$ and $h_\lambda=v_p(\lambda)$, and suppose
\[
     0<h_\alpha,h_\beta<d,\qquad h_\alpha+h_\beta=d .
\]
Choose a coefficient field containing the roots and enlarge it for period
normalizations if needed.
Fix the two periods of $f$ as in Barrera Salazar and Williams (BSW)
\cite{BSW}, Section 7. Let $P_\lambda$ be the $p$-adic $L$-function of
the $\lambda$-stabilization of $f$, and let $Q_\lambda$ be its quadratic
twist distribution for $\chi_{K/\Q}$ in BSW's Theorem 7.1 convention.
In particular the twist uses the periods of $f$, not an independently
chosen integral period of the twisted newform. For
$\lambda,\mu\in\{\alpha,\beta\}$ let $F_{\lambda\mu}$
be the Bianchi distribution obtained from the new vector of the base
change, refined by $\lambda$ at $\mathfrak p$ and $\mu$ at
$\bar{\mathfrak p}$. Use the same interpolation period for all four,
namely
\[
 \Omega_F=\frac{(-1)^k w_K\Omega_f^+\Omega_f^-}
                 {2\tau(\chi_{K/\Q})},
\]
as in BSW (7.1), where $w_K=|\mathcal O_K^\times|$ and $\tau$ is
the Dirichlet Gauss sum in their convention. Denote the restriction to
characters pulled back by the norm by $\Delta^*$.

\begin{theorem}
Under these hypotheses, with the above common normalizations,
\[
 \Delta^*F_{\alpha\beta}=\Delta^*F_{\beta\alpha}
       =\frac{P_\alpha Q_\beta+P_\beta Q_\alpha}{2}.
\]
This applies to weight $2$ without an additional lower bound on
$v_p(a_p)$. It does not assert a comparison of integral periods.
\end{theorem}

\paragraph{The diagonal input.}
The base change is cuspidal since $f$ has no CM by $K$. Use its
actual tame conductor $\mathfrak n_0$, not necessarily the extended
rational level. The two-place stabilizations have level
$\mathfrak n_0\mathfrak p\bar{\mathfrak p}$, with the same pair of
Hecke roots at each split prime. Thus the rational and Bianchi
refinements satisfy BSW Conditions 2.2; cf. their Section 2.2 and Remark 3.6.
The slope bound is strict at each place. BSW Theorem 2.10 gives
noncriticality; the rational refinements are decent by Definition 5.5.
The Bianchi refinements are smooth over the parallel weight space
in the sense of BSW, Section 5.3, by noncriticality, classical multiplicity
one and their Proposition 4.5. The two diagonal refinements are
base changes of the respective rational refinements. Hence BSW
Theorem 7.5 gives their cyclotomic factorizations up to nonzero
scalars. To fix each scalar, take the last critical weight and a
sufficiently deep cyclotomic finite-order twist with nonzero complex
value. For $k>0$ this follows from absolute convergence of the Euler
products at that weight; for $k=0$ use the nonvanishing described in
BSW Remark 7.10 for $f$ and its primitive quadratic twist.
The twists are ramified at $p$, so there is no interpolation
Euler zero at these points. The common normalizations above and
BSW Proposition 7.8 give equality at that evaluation. Consequently
\begin{equation}
 \Delta^*F_{\lambda\lambda}=P_\lambda Q_\lambda
             \quad(\lambda=\alpha,\beta).
 \label{diag}
\end{equation}

\paragraph{Ramified interpolation.}
For a classical character $\theta$ of critical type $(i,j)$,
$0\le i,j\le k$, of positive conductor exponents $m,n$ at
$\mathfrak p,\bar{\mathfrak p}$, Williams' interpolation formula
\cite[Theorems 7.3--7.4]{W} and BSW (2.3) give
\begin{equation}
 F_{\lambda\mu}(\theta)=\lambda^{-m}\mu^{-n} B(\theta),
             \qquad B(\theta^c)=B(\theta).
 \label{interp}
\end{equation}
Here $c$ denotes field conjugation, acting on characters by pullback,
not on their values. Both local interpolation Euler factors are one.
The normalized twisted complex value does not depend on the
stabilizations, since both $p$-parts are removed by ramification.
It is invariant under conjugation of the ideals and exchange of the
two infinity exponents, as the form is a base change and the
archimedean factors are symmetric. The quotient of character factors
at the conductor representative in BSW (2.3) is covariant by choosing
conjugate representatives. The Gauss sum in Williams Section 1.2.3 has
summands, for $\psi=\theta^{-1}$ and $\delta=\sqrt{D_K}$,
\[
 \psi((a)\mathfrak f)\psi_\infty(a/\delta)
             \exp(2\pi\mathrm i\operatorname{Tr}_{K/\Q}(a/\delta)).
\]
For conjugate conductor use $-\bar a$ in place of $a$.
The ideal argument is conjugated and $(-\bar a)/\delta=
\overline{a/\delta}$, so the infinity factor and additive character
are preserved. This gives the invariance in \eqref{interp} without an
extra sign. The analogous sufficiently deep one-variable
interpolation of BSW Theorem 7.1 gives
\begin{equation}
 P_\beta(\eta)=rP_\alpha(\eta),\qquad
 Q_\beta(\eta)=rQ_\alpha(\eta),\qquad r=(\alpha/\beta)^n ,
 \label{ratio}
\end{equation}
for a cyclotomic critical character $\eta$ of conductor $p^n$.
No division by either interpolation value is involved here.

\section{Growth and uniqueness}
For an analytic series on the open unit disk let
$\|H\|_\rho=\max_l |a_l|\rho^l$ for $H=\sum_l a_l X^l$.
Put $\rho_N=p^{-1/\varphi(p^{N+1})}$. For a distribution of
order $s$ in a principal-unit coordinate, the corresponding
Mellin transform satisfies $\|H\|_{\rho_N}=O(p^{sN})$.
Indeed, on $|X|\leq\rho_N$ the character $z\mapsto(1+X)^z$
has bounded norm on analytic cells $z=a+p^{N+C}t$, with $C$ an
absolute constant. To see this, take $C$ large enough that
$(1+X)^{p^{N+C}}-1$ has radius strictly less than
$p^{-1/(p-1)}$ and use the exponential of
$t\log((1+X)^{p^{N+C}})$. The order-$s$ admissibility estimate
on these cells gives the asserted bound; the same estimate with a
fixed character in the other variable retains the order in the
varying variable. With both variables of radius $\rho_N$ the
separate orders give the sum of the orders in the exponent.
We use Williams' admissibility statements in Section 7 with the two
orders $(h_\lambda,h_\mu)$ and their one-variable analogues in BSW.
Thus on principal-unit cosets the separate orders of
$F_{\lambda\mu}$ are bounded by $(h_\lambda,h_\mu)$, and the
cyclotomic restriction has order at most $h_\lambda+h_\mu$.
The norms of $P_\lambda,Q_\lambda$ are bounded in order by
$h_\lambda$. These statements permit finite unions of cosets and
fixed translates; the distribution norm estimates use the maximum
over disjoint cells.

\begin{lemma}[Zero-counting bound]
Let $u$ topologically generate $1+p\Z_p$. Suppose that for all
sufficiently large $n$ and all primitive $p^n$-th roots $\zeta$,
an analytic $H$ has a zero of multiplicity at least $a$ at each
$u^j\zeta-1$, $0\le j<d$. If
$\|H\|_{\rho_N}=O(p^{sN})$ with $s<ad$, then $H=0$.
\end{lemma}
\begin{proof}
Otherwise divide out an initial power of $X$ so that $H(0)\ne0$,
which costs a bounded factor in the norm estimate. All listed zeros
are distinct since $u$ has infinite order and $j$ is integral.
Their moduli for large $n$ are $p^{-1/\varphi(p^n)}$.
Factor out the linear factors for the listed roots from a fixed
large $n_0$ through $N$, each repeated $a$ times, on the closed
disk of radius $\rho_N$. The quotient is analytic there.
By multiplicativity of the Gauss norm and its bound from below by
the constant coefficient of the quotient, the norm of $H$ is
at least
\[
 |H(0)|p^{ad\sum_{n=n_0}^N(1-\varphi(p^n)/\varphi(p^{N+1}))}.
\]
The sum is $N-O(1)$, since the geometric sum of the fractions is
bounded, contradicting $s<ad$. The same proof works with $u^{-1}$,
if the inverse convention for algebraic characters is used.
\end{proof}

\paragraph{Ray-class components.}
Write $G=\varprojlim_l\mathrm{Cl}_K(p^l\mathcal O_K)$.
The ray-class exact sequence embeds the product $U=U_1\times U_2$
of the principal units $1+p\Z_p$ at the two split primes as an open
subgroup of $G$. The kernel on local units is the finite group of
global units, and its intersection with $U$ is trivial since the
local principal units are torsion-free. The quotient $G/U$ is finite
whether or not $p$ divides the class number. A locally analytic
character of $U$ extends to $G$ over $\Cp$: adjoining one finite
quotient generator at a time amounts to choosing a root of the
already assigned value of a power of that generator. The finitely
many translates preserve continuity and local analyticity.
All extensions differ by characters of $G/U$.
The latter characters do not alter deep conductor exponents,
which are determined on the local principal units. A local algebraic
power times a character of order $p^n$ in the coordinate of a
topological generator has conductor exponent $n+1$ for $n\ge1$,
since the algebraic power is unramified as an algebraic factor in
the conductor convention.

To make explicit the uniqueness argument across the components,
restrict a distribution to each coset $gU$ and translate back to
$U$. At any pair of local characters choose an extension $\theta_0$.
The contribution of the coset is its translated Mellin transform
evaluated at that pair, multiplied by $\theta_0(g)$. For a different
extension $\theta_0\xi$ the contribution acquires the factor
$\xi(g)$, $\xi\in(G/U)^\wedge$. Finite-character orthogonality
therefore recovers each translated evaluation from the global
evaluations. In particular if the global evaluations vanish on all
extensions at all deep classical first coordinates with a fixed
deep classical second coordinate, the translated one-variable
Mellin transforms have the same zeros. If their first-variable
order is less than $d$, the lemma makes them identically zero on
that slice. The same argument is available with the variables
interchanged. This procedure does not require the quotient order to
be a $p$-adic unit.

\section{Mixed refinements}
By \eqref{interp} and the ray-class argument, for a fixed deep
critical second coordinate of exponent $n$, the identity on the whole slice is
\begin{equation}
 F_{\lambda\beta}=(\alpha/\beta)^n F_{\lambda\alpha}.
 \label{slice}
\end{equation}
In fact the difference at the displayed ratio has order at most
$h_\lambda<d$ in the first variable, and vanishes on every
extension of the deep classical pairs in that slice. Similarly
one may change the first refinement on a fixed deep critical first
coordinate. Moreover $F_{\mu\lambda}=c^*F_{\lambda\mu}$:
the difference has the same separate growth bounds in corresponding
variables and vanishes on deep critical pairs by \eqref{interp}.
Apply the same ray-class argument and lemma successively in the
two variables. In particular each diagonal refinement is symmetric.

Consider a deep cyclotomic critical character $\eta$ with exponent
$n$, and use identical local coordinates at the split places
via their identifications with $\Q_p$. The norm multiplies the
local units, so its character pullback sets the two Mellin coordinates
equal. Equal coordinates also give identical derivatives of the
coordinate functions along this diagonal. The diagonal at $\eta$ lies
on slices to which \eqref{slice} and its first-coordinate version
apply. Locally holding one coordinate fixed and differentiating in
the other is valid on the character space: the restriction to the
open principal units gives coordinates locally, since adjoining roots
of nonzero values defines etale maps in characteristic zero.
At the point above $\eta$, with $r$ as in \eqref{ratio}, these slice
equalities give
\[
 \partial_1F_{\alpha\beta}=r\partial_1F_{\alpha\alpha},
 \qquad
 \partial_2F_{\alpha\beta}=r^{-1}\partial_2F_{\beta\beta}.
\]
The conjugation symmetry makes the two partial derivatives of each
diagonal refinement equal at that point. By the chain rule and
\eqref{diag},
\[
   2(\Delta^*F_{\alpha\beta})'
     =r(P_\alpha Q_\alpha)'
             +r^{-1}(P_\beta Q_\beta)' .
\]
At this character, the product rule and the two value identities
\eqref{ratio} give exactly
$(P_\alpha Q_\beta+P_\beta Q_\alpha)'$ on the right.
Here $r$ is a constant for this calculation at the chosen point:
the argument does not differentiate a conductor-dependent ratio as
a function of the cyclotomic variable. The values themselves agree
by \eqref{slice}, \eqref{diag} and \eqref{ratio}.
The difference
\[
       2\Delta^*F_{\alpha\beta}
                   - P_\alpha Q_\beta-P_\beta Q_\alpha
\]
has order at most $d$ and double zeros at all such points.
On every cyclotomic tame component each critical weight supplies
one complete primitive ladder of deep characters. The lemma applies
with $a=2$, since $d<2d$. This proves the first formula for the
mixed refinement. The other follows by conjugation, which fixes
characters pulled back from the norm.

\paragraph{Relation to earlier formulas.}
We use the diagonal formulas of BSW, whose Remark 7.11 points to the
mixed-refinement question. Lei \cite[Theorem B]{Lei} proves a formula
for the sum of the mixed restrictions in a weight-two range.
Once conjugation compatibility is known, the sum determines the
individual restrictions in the common normalization. The proof here
does not use that sum formula, and concerns the full small-slope
range within the stated weight and refinement hypotheses.

\noindent AI assistance was used.
\end{document}